\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Top}{\operatorname{top}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\mv}[1]{\langle #1\rangle}
\newcommand{\mono}{\mathrm{inj}}
\newcommand{\all}{\mathrm{all}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{2 January 2027}
\title[Persistence with a marked terminal class]{The order of persistence modules with a marked terminal class}
\subjclass[2020]{Primary 55N31, 16G20; Secondary 03B25, 06A07}
\keywords{multiparameter persistence, subspace representations, marked classes, critical posets, decidability}
\hypersetup{pdftitle={The order of persistence modules with a marked terminal class},pdfauthor={Santiago Pineda Montoya}}
\thanks{Preprint, version 1.0. \href{https://doi.org/10.5281/zenodo.25910243}{doi:10.5281/zenodo.25910243}. \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
We compare persistence modules over a finite poset by linear natural
transformations preserving a nonzero vector at its greatest element.
For modules with injective structure maps we classify the first-order
theory of the resulting order. Each of Kleiner's five critical posets
below the maximum forces undecidability over every field, already for
sentences with an existential block followed by a universal block.
In the absence of these obstructions, two disjoint two-element chains
and an isolated point recover the first-order theory of the field by
uniform translations in both directions. If this configuration too is
absent, all infinite fields give the same decidable theory and the
number of classes over a field of size \(q\) is polynomial in \(q-2\).
The first rectangles of unconditional undecidability are \(3\times6\)
and \(4\times4\), up to transposition. The classification transfers to
positive persistent homology. For unrestricted modules, taking terminal
images induces an order isomorphism precisely when every principal
ideal strictly below the maximum is a chain.
\end{abstract}
\maketitle\enlargethispage{3pt}
\tableofcontents

\section{The classification}

Let \(K\) be a field and \(P\) a finite poset with greatest element \(t\). A persistence module is a functor from \(P\) to finite-dimensional \(K\)-vector spaces. Write \(M_{su}:M_s\to M_u\) for its map when \(s\le u\).
Dimensions are unbounded across modules. A marked module is a pair \((M,x)\), with \(0\ne x\in M_t\). Put
\[
 (M,x)\le (N,y)\quad\Longleftrightarrow\quad
 \text{some natural transformation }f:M\longrightarrow N
 \text{ satisfies }f_t(x)=y .
\]
The quotient by mutual comparison is an order. Write \(\OO_{\all}(P,K)\) for this order and \(\OO_{\mono}(P,K)\) for the version obtained using only modules whose structure maps are injective. In both cases \(f\) can be any linear natural transformation. For a fixed pair, the test is a finite system of linear equations.
One can compute the morphism space and then impose the terminal
condition. For algorithms for computing morphism spaces of poset
representations see \cite{Jen}. Our problem concerns arbitrary first-order sentences about the full order, in the language \(\{\le\}\), with equality. Write \(\Th\) for
the set of true first-order sentences of a structure. A theory is
decidable if membership has an algorithm. The relation \(\le_T\)
denotes Turing reducibility of sets of sentences and \(\equiv_T\)
denotes reducibility both ways. We write \(\Th(K)\) for the theory of
the field in the language of rings. The constants \(0,1\) and additive
inverse are definable from \(+,\cdot\). We take \(\N\) to contain zero.

Set \(S=P\setminus\{t\}\). A module with injective structure maps is, up to isomorphism, a system of subspaces \(M_s\subseteq M_t\), \(s\in S\), increasing with \(s\). Its morphisms are precisely linear maps on the ambient spaces respecting all the subspaces. We use \(\mv{v_1,\ldots,v_d}\) for the linear span of vectors.
Write \((a_1,\ldots,a_r)\) for the disjoint union of chains with the indicated numbers of elements. Let \(\mathsf N\) have relations \(a<b,\ c<b,\ c<d\) and no other strict comparabilities. The five critical posets of Kleiner \cite{Kl} are
\begin{equation}\label{critical}
 (1,1,1,1),\quad (2,2,2),\quad (1,3,3),\quad (1,2,5),\quad
 \mathsf N\sqcup(4).
\end{equation}
Throughout, containment means containment as an \emph{induced} subposet. An indecomposable system is a nonzero system that cannot be written
as a sum of two nonzero systems. When \(S\) avoids this list, its
subspace category has finite representation type, meaning that only
finitely many indecomposable systems occur up to isomorphism. Let \(b(S,K)\) be the largest ambient dimension of an indecomposable system in that case.

Write \(D=(1,2,2)\) for two two-element chains and one isolated point, with no comparisons between the chains or with that point.

\begin{theorem}\label{main}
For each fixed \(P,K\) the following assertions hold.
\begin{enumerate}
\item If \(S\) contains a poset in \eqref{critical}, both \(\Th(\OO_{\mono}(P,K))\) and \(\Th(\OO_{\all}(P,K))\) are undecidable. A single effective reduction works for every such \(P,K\).
\item If \(S\) avoids \eqref{critical} and contains \(D\), then
\[
   \Th(\OO_{\mono}(P,K))\equiv_T\Th(K,+,\cdot).
\]
Both translations are effective without named parameters, uniformly in the field.
\item If \(S\) avoids \eqref{critical} and \(D\), the theory of \(\OO_{\mono}(P,K)\) is decidable. For this \(P\), all infinite fields yield elementarily equivalent orders. There is a polynomial \(f_P\in\N[z]\) with
\[
      |\OO_{\mono}(P,\F_q)|=f_P(q-2)
\]
for every prime power \(q\).
\end{enumerate}
In both finite-type cases the order is finite for finite \(K\).
\end{theorem}

Over any field, containment of \(D\) in the finite-type case is equivalent to \(b(S,K)\ge3\). A projective plane then appears in a definable quotient. In the other finite-type case, three chains give a consistent choice of coordinates on all the projective lines. For finite fields both theories in part two are decidable.
The same incidence constructions recover the field operations over
finite and infinite fields. Section~\ref{grid} gives an explicit list for grids, and Section~\ref{topology} specifies the geometric interpretation of the mark and the allowed comparisons.

\paragraph{Relation to earlier results.}
The subspace classification and root calculation are classical results of Kleiner, Drozd and Drozd--Kubichka \cite{Kl,Dr,DK}. Their invariants concern the subspace category. Our object is the order obtained after marking one vector and then passing to mutual comparison. This operation retains information about all maps between indecomposables. Franek and Kr\v{c}\'al \cite{FK} use compatible points throughout a persistence module to study robust zero sets. Here only the last space is marked. We use the correspondence between pointed objects and formulas familiar from the model theory of modules \cite{Pr}. We make its subspace version explicit below.

For the classical undecidability of the restricted word problem
for subspace lattices in all finite dimensions over a fixed field,
see Lipshitz \cite[Theorem~3.6]{Lip}.
The group encoding in lattices is related to the consistency
problems studied by Herrmann, Tsukamoto and Ziegler
\cite[Theorem~8 and Corollary~24]{HTZ}. Their condition (III)
includes all finite dimensions over one field of characteristic
zero. For fixed positive characteristic \(p\), that hypothesis on
dimensions and characteristics fails at \(d=p-1\). Our Horn
implications allow a designated inequation in a counterexample.
This lets us use permutation representations over every field.
Dudakov \cite{Dud} studies the common theory of subspace lattices
of finite vector spaces. Our field is fixed, and the order is a
single structure built from all diagrams over the chosen poset. We need to recognize suitable lattices inside a single order and to control every choice admitted by the interpreting formula. This is where semisimple quotients enter. Our claims concern the classification of the terminal comparison order, its small cases and their homological consequences. The cellular realization in positive degree follows the ideas of
Carlsson and Zomorodian \cite{CZ} and Lesnick \cite{Les}. We also
use the distinction between realizability and realizability up to
direct summands developed by Bauer, Botnan, Oppermann and Steen
\cite{BBOS}. The prime-field models in Lemma~\ref{roots} yield
direct realization of every injective diagram in finite subspace
type. In infinite subspace type, the same conclusion is unnecessary
for our undecidability argument.

\section{Subfunctors and subspace lattices}\label{functor}

Let \(\C\) be a small skeleton of either category of diagrams. It is \(K\)-linear, additive and Hom-finite. Idempotents split at each vertex. A direct summand of a diagram with injective maps still has injective maps. Every object is a finite sum of indecomposables by induction on total dimension. Fitting decomposition at all vertices makes every endomorphism of an indecomposable either invertible or nilpotent. Indeed for a common sufficiently large power, the kernels and images
at the vertices give a direct sum of subdiagrams because all maps
intertwine the endomorphisms. Thus on an indecomposable every nonunit
\(f\) has \(1-f\) invertible. Its endomorphism ring is local, and
Krull--Schmidt gives uniqueness of decompositions up to permutation
and isomorphism. Let \(U(M)=M_t\), with \(U(f)=f_t\). In the category of covariant
\(K\)-linear functors from \(\C\) to vector spaces, subobjects of
\(U\) are families of subspaces preserved by every \(U(f)\).
Sums, intersections and quotients are computed pointwise. A
subfunctor is finitely generated if it is the smallest one
containing a prescribed finite family of vectors at specified
objects.

\begin{lemma}\label{fg}
The opposite of the comparison order, with a new least element adjoined, is the inclusion order \(\LL\) of finitely generated subfunctors of \(U\).
\end{lemma}
\begin{proof}
Associate to a possibly zero vector \(x\in U(M)\) the subfunctor
\[
 A_x(Y)=\{U(f)x:f\in\Hom(M,Y)\}.
\]
Then \(A_y\subseteq A_x\) is equivalent to the comparison from \(x\) to \(y\), by evaluating at the object carrying \(y\). This family is precisely the subfunctor generated by \(x\), since
it contains \(x\) at \(M\) and naturality forces every displayed
image. Finite sums of such subfunctors are obtained from the tuple
of the generators on the direct sum. A zero vector gives precisely the zero subfunctor.
\end{proof}

Reversal and adjoining a least element can be handled syntactically, splitting each quantifier into the new point and the old domain. Conversely the new point is definable. The join on \(\LL\) is sum and is definable by the order.

Use the vector-space language with scalar multiplication by each
element of \(K\). A positive primitive formula is an existentially
quantified finite conjunction of atomic formulas. Here these atoms
are homogeneous linear equations or, when subspace predicates are
present, membership conditions on linear terms.

\begin{prop}\label{pp}
For either category \(\LL\) is the lattice of positive primitive (pp) formulas for diagrams, in one free variable at \(t\), ordered by implication modulo equivalence. For injective diagrams it can equally be described as the lattice of one-variable positive primitive formulas on \(K\)-spaces with one increasing family of unary subspace predicates indexed by \(S\), modulo equivalence and ordered by implication. One obtains the same equivalences on arbitrary and on finite-dimensional systems.
\end{prop}
\begin{proof}
For the first description use one vector sort at each grade and the structure maps as function symbols. An existentially quantified finite system of homogeneous linear equations in these sorts has a finite free realization. Indeed, a generator born at \(s\) gives one copy of \(K\) at each \(u\ge s\), with the identity maps on its support. On the direct sum of these diagrams quotient by the subdiagram generated by the equations, and mark the class of the free generator. Maps to a target are exactly the tuples solving the system. Conversely finite bases at all grades, the matrices for the structure maps and the coordinates of a marked vector give such a presentation. For injective targets any map from a free realization factors through the diagram of its images in its terminal space, because its kernel contains the kernels of the maps to \(t\). This yields a realization within the injective category with the same possible images of the mark.

For the second description, a formula existentially quantifies some coordinates and takes a finite conjunction of homogeneous linear equations and conditions that linear combinations belong to specified subspaces. Form the free vector space on the variables modulo the linear equations. At \(s\) take the span of all combinations required to lie in predicates with index at most \(s\). The class of the free variable is the mark. Solutions in any system are exactly its images under morphisms. Conversely, a basis of the ambient space, a basis of each distinguished subspace in these coordinates and the coordinates of the mark give such a formula, using existential variables for the images of the ambient basis. Implications can therefore be tested on finite-dimensional free realizations. Intersection and sum correspond to conjunction and the existential expression for a sum of two solutions.
\end{proof}

For a functor \(T\) let \(\rad T\) denote the intersection of its
maximal proper subfunctors and \(\Top T=T/\rad T\). A simple functor
is nonzero with no proper nonzero subobject. We call a finite sum
of simple functors semisimple of finite length.

\begin{lemma}\label{head}
For \(A,B\le T\) in \(\LL\), put
\begin{equation}\label{sup}
 A\sqsubseteq_T B\quad\Longleftrightarrow\quad
 \forall C\le T\quad (A\vee C=T\ \Longrightarrow\ B\vee C=T).
\end{equation}
Modulo mutual comparison this gives precisely the subobject lattice of \(H=\Top T=T/\rad T\). Here \(H\) is semisimple of finite length, and endomorphism rings of its subobjects are finite-dimensional over \(K\).
\end{lemma}

\begin{proof}
For indecomposable \(X\), write \(\mathcal P_X=\Hom(X,-)\). The maps out of \(X\) with no left inverse form the unique maximal subfunctor \(J_X\) of \(\mathcal P_X\). Indeed \(f:X\to Y\) belongs to it exactly when \(gf\) belongs to the radical of \(\End(X)\) for every \(g:Y\to X\). This condition is additive and closed under postcomposition. A map with a left inverse generates the identity by postcomposition, and hence the whole representable. Thus \(S_X=\mathcal P_X/J_X\) is simple. Every simple occurs in this way. A nonzero element of its value
at any object induces a nonzero map from that representable by
Yoneda, and a restriction to some indecomposable summand is still
nonzero, hence surjective. Its endomorphism ring is the opposite of the residue division algebra of \(\End(X)\), by evaluation on the identity. In particular it is finite-dimensional.

A finite sum of representables surjects onto \(T\) by choosing
generators and then decomposing their source objects. Every map from this sum to a simple kills the corresponding sum of \(J_X\)'s. Each maximal subfunctor of \(T\) is the kernel of a map onto a
simple. The image in \(T\) of the sum of the \(J_X\)'s is therefore
contained in \(\rad T\), making \(H\) a quotient of a finite sum
of the \(S_X\)'s. Any subobject of this semisimple quotient is a finite sum of
simples. Its endomorphism ring is a product of matrix rings of finite size
over their endomorphism division rings, hence finite-dimensional
over \(K\).

Every proper subfunctor of \(T\) lies in a maximal one. Indeed a chain of proper subfunctors cannot have union \(T\) by finite generation, so Zorn's lemma applies. Hence \(A+C=T\) is equivalent to \(\bar A+\bar C=H\), with bars denoting images. Every subobject of \(H\) has a finitely generated lift because it is a finite sum of simples and we may lift its generators. If \(\bar A\not\subseteq\bar B\), project \(H/\bar B\) onto a simple summand on which the image of \(\bar A\) is nonzero. Lift the kernel of the composite from \(H\) to a finitely generated \(C\le T\). Then \(A+C=T\) and \(B+C\ne T\). The converse follows by monotonicity. Thus \eqref{sup} tests inclusion of images even if the radical itself is not finitely generated.
\end{proof}

\begin{lemma}\label{brick}
Suppose \(\End(X)=K\) by scalars and \(\dim U(X)\ge r\). Some choice of \(T\) in Lemma~\ref{head} gives \(\Sub(K^r)\), the entire subspace lattice.
\end{lemma}
\begin{proof}
Choose independent \(x_1,\ldots,x_r\in U(X)\) and let \(T\) be their generated subfunctor. The kernel of the epimorphism \(\mathcal P_X^r\to T\) lies in \(J_X^r\). Otherwise there would be a relation \(\sum U(f_i)x_i=0\) in \(U(Y)\) with some \(f_i:X\to Y\) admitting a left inverse. Applying that inverse gives a scalar relation with coefficient one at \(i\). It follows that \(T\) surjects onto \(S_X^r\), and every map to a simple factors through that quotient. Thus \(\Top T=S_X^r\), whose subobjects correspond to subspaces of \(K^r\) by \(\Hom(S_X,-)\).
\end{proof}

\section{An obstruction to decidability}\label{obstruction}

\begin{prop}\label{large}
If objects \(X\) with \(\End(X)=K\) have unbounded \(\dim U(X)\), the comparison order has undecidable first-order theory.
\end{prop}
\begin{proof}
We describe a uniform sentence for each finite group presentation. In the quotient from \eqref{sup} we use sums and intersections, which are definable as least upper and greatest lower bounds in that quotient. Choose three nonzero subobjects \(E_1,E_2,E_3\) in direct sum with sum \(H\). Directness is expressed by
\[
 E_1\cap E_2=0,\qquad (E_1+E_2)\cap E_3=0 .
\]
Inside \(E_i+E_j\) the common complements of both factors are exactly the signed graphs \(G_{ij}(f)\) of isomorphisms \(f:E_i\to E_j\). In coordinates these graphs consist of vectors \(x-f(x)\). This calculation is valid in each isotypic component, a category of vector spaces over a division ring. Reading the graph backwards gives the inverse. For distinct indices we have
\[
 G_{ik}(gf)=\bigl(G_{ij}(f)+G_{jk}(g)\bigr)\cap(E_i+E_k),
\]
since the middle coordinate must cancel.

Require isomorphisms \(u:E_1\to E_2\), \(v:E_2\to E_3\) by choosing their graphs. All graphs from \(E_1\) to \(E_2\) of isomorphisms now model \(\Aut(E_1)\), identifying \(f\) with \(u^{-1}f\). The identity is \(u\). The factors are ordered so that the graph
for \(g\) multiplied by the graph for \(f\) represents
\((u^{-1}g)(u^{-1}f)\). To compute the product corresponding to \(gu^{-1}f\), form successively \(vg\), \((vg)u^{-1}\), \(((vg)u^{-1})f\) and postcompose by \(v^{-1}\). Every step has three distinct indices. Thus group multiplication and inversion have first-order definitions.

Given the presentation, require a graph for each generator, impose the relators and require at least one generator different from the identity. Quantify \(T\), the blocks, the identifications and the graphs. Use representatives and mutual comparison in \eqref{sup} throughout. Representatives of the quotient range over \([0,T]\) and
comparisons there use \(\sqsubseteq_T\). Reversing the order and
eliminating the new point as in Lemma~\ref{fg} yields a sentence
of the original pure order with no external constants.

If the presented group has a nontrivial finite quotient of order \(m\), the regular action gives a nontrivial representation by permutation matrices of size \(m\) over \(K\), in every characteristic. Lemma~\ref{brick} with \(r=3m\) supplies a witness. Conversely, any witness gives a nontrivial homomorphism into \(\Aut(E_1)\). By Lemma~\ref{head}, the algebra \(\End(E_1)\) is finite-dimensional over \(K\). Its units act faithfully by left multiplication. Thus the image is a nontrivial finitely generated linear group and has a nontrivial finite quotient.

For the last fact, take the subring generated over the prime ring by all entries of the generators and their inverses. Localize at a nonzero entry of the difference of a nonidentity image matrix and the identity. Reduction modulo a maximal ideal preserves this difference and gives a finite field, since a field finitely generated as a ring is finite.
Indeed in positive characteristic this follows from Zariski's lemma
over the prime field. In characteristic zero that lemma first gives
a finite extension of \(\Q\). After inverting one positive integer
\(N_0\), every ring generator is integral over
\(\mathbb Z[1/N_0]\) by clearing the denominators in its monic
polynomial. The whole field would then be integral over this ring.
Taking the inverse of a prime coprime to \(N_0\) contradicts
integrality, as one sees by clearing its powers from a monic
equation. This is the usual proof of Mal'cev's residual finiteness theorem, also used in \cite{BW}. It works for every semisimple head admitted by \eqref{sup}, even with several simple types. Bridson and Wilton \cite[Theorem~A]{BW} proved that the existence
of a nontrivial finite quotient of a finitely presented group cannot
be decided from its presentation.
\end{proof}

\section{Explicit systems for all five obstructions}\label{systems}

\begin{lemma}\label{seed}
For each poset in \eqref{critical}, delete the minimal point \(z\) of its last chain. The remaining poset has a subspace system \(Y\) on \(E=K^m\) whose endomorphisms are scalars, such that the first remaining space on that chain is a plane \(H\). If the chain disappears take \(H=E\).
\end{lemma}

\begin{proof}
Use the standard basis \(e_1,\ldots,e_m\) of \(K^m\) and write
\(F_i=\mv{e_1,\ldots,e_i}\). We give all systems explicitly.

\smallskip\noindent
\textit{Four singletons.} In \(K^2\) use the two coordinate lines and the diagonal. Preserving the first two forces a diagonal matrix, and the third equates the diagonal entries.

\smallskip\noindent
\textit{Three chains of length two.} In \(K^3\) take the two opposite coordinate flags
\[
 F_1\subset F_2,\qquad \mv{e_3}\subset\mv{e_2,e_3}
\]
and \(H=\mv{e_1-e_2,e_2-e_3}\). An endomorphism is diagonal by the two flags. Preserving the coordinate-sum kernel makes it scalar.

\smallskip\noindent
\textit{The poset \((1,3,3)\).} In \(K^4\) take \(F_1\subset F_2\subset F_3\), the partial flag \(H=\mv{e_3,e_4}\subset\mv{e_2,e_3,e_4}\) and the plane
\[
 \mv{e_1+e_3+e_4,e_2+e_4}.
\]
The flags force blocks \(a,b,C\) with \(C\) upper triangular on the last two coordinates. The plane forces \(C(e_3+e_4)=a(e_3+e_4)\) and \(Ce_4=be_4\). Comparing the last coordinates gives \(a=b\), and the two vectors span \(H\).

\smallskip\noindent
\textit{The poset \((1,2,5)\).} In \(K^6\) take the flags
\[
 H=F_2\subset F_3\subset F_4\subset F_5,\qquad
 \mv{e_5,e_6}\subset \mv{e_3,e_4,e_5,e_6}
\]
and the three-space
\[
 W=\{(y,z,x,x+z,x,x+y):x,y,z\in K\}.
\]
The two flags force three diagonal blocks of size two, the last two upper triangular. The induced endomorphism of \(W\), in its \(x,y,z\) parameters, preserves the kernels of the three block projections, namely the three axes. It is therefore diagonal. Upper triangularity on the last two blocks makes \(x+z\) and \(x+y\) eigenvectors of the dual map. Thus the diagonal entries are equal. All three block projections are surjective, so the ambient map is scalar.

\smallskip\noindent
\textit{The poset \(\mathsf N\sqcup(4)\).} In \(K^5\) use
\[
 Y_a=F_2,\quad Y_b=F_4,\quad Y_c=\mv{e_3},\quad
 Y_d=\mv{e_3,e_4,e_5}.
\]
Take \(H=\mv{e_1+e_4,e_2+e_5}\), then enlarge \(H\) by \(e_3+e_5\), then by \(e_4+e_3\). The \(\mathsf N\)-part forces two diagonal blocks of sizes two and three, the latter upper triangular since it preserves \(Y_c\subset Y_b\cap Y_d\). Preserving \(H\) forces the two-space \(\mv{e_4,e_5}\) to be invariant with the same matrix as on \(F_2\). On \(E/H\), identified with \(Y_d\), the matrix is now
\[
 \begin{pmatrix}a&0&0\\0&b&c\\0&0&d\end{pmatrix}.
\]
The next flag step forces \(c=0,\ d=a\). The last forces \(b=a\). These verifications also hold in characteristic two.
\end{proof}

\begin{prop}\label{five}
For either category, if \(S\) contains a critical poset, there are systems with scalar endomorphisms of unbounded terminal dimension.
\end{prop}
\begin{proof}
For each integer \(n\ge1\), on the poset with \(z\) removed take \(Y\otimes K^{n+1}\), a direct sum of \(n+1\) copies of the corresponding system in Lemma~\ref{seed}. Every endomorphism of this system is \(I_E\otimes C\). Choose a basis \(h_1,h_2\) of \(H\) and let \(u_j\) be the standard basis of \(K^{n+1}\). Restore \(z\) with subspace
\[
 \mv{ h_1\otimes u_j+h_2\otimes u_{j+1}:1\le j\le n}.
\]
For this subspace to be invariant is precisely to have \(CA=AC_0,\ CB=BC_0\) for some \(C_0\in M_n(K)\), where \(M_n(K)\) denotes the square matrices of size \(n\)
and \(A,B:K^n\to K^{n+1}\) send the \(j\)-th basis vector to \(u_j,u_{j+1}\) respectively. Comparing columns gives that column \(j+1\) of \(C_0\) is column \(j\) shifted down one place with an initial zero, and the last entry of column \(j\) vanishes for \(j<n\). Reading the vanishing last entries backwards shows that every entry
below the first in the initial column vanishes. The shift recurrence
then makes \(C_0\) scalar, and \(C\) is the same scalar because the images of \(A,B\) span.

Extend this system on the critical subposet \(R\) to \(S\) by assigning to \(s\) the sum of the spaces at \(r\in R\) with \(r\le s\). Keep \(E\otimes K^{n+1}\) as the terminal space. On \(R\) the original spaces are unchanged. Precisely the maps preserving those spaces preserve all assigned sums. This gives the same endomorphism ring in either category and terminal dimension \(m(n+1)\).
\end{proof}

Propositions~\ref{five} and \ref{large} prove part one of Theorem~\ref{main}. The use of the full category in Lemma~\ref{head} is essential to the proof for unrestricted diagrams. An embedding of a complicated suborder alone would be insufficient.

\paragraph{Finite checks.}
For each system of Lemma~\ref{seed}, impose the equations \(\lambda Mv=0\) for a basis of each assigned subspace and a basis of its annihilator. Integer elimination using unit pivots gave \(3,8,15,35,24\) pivots in the order of \eqref{critical}. The identity matrix is always a solution. As a separate check, the accompanying program \texttt{critical.py} computed the ranks of the full systems on a GPU over each prime field of order at most 31 for \(0\le n\le4\), where \(n=0\) denotes the system before restoration. All 275 ranks were \(m^2(n+1)^2-1\). The proofs above apply independently of these computations.

\subsection{Actual intervals and the universal theory}

A universal lattice sentence is a quantifier-free formula preceded
by universal quantifiers. A universal Horn implication here means
the universal closure of a finite conjunction of equations implying
one equation. The signature below has no constants.

\begin{prop}\label{intervals}
For either category with \(S\) containing a critical poset, \(\LL\) has intervals isomorphic to \(\Sub(K^r)\) for all \(r\ge1\). In the signature \(\{\wedge,\vee\}\) its universal theory equals the common universal theory of these subspace lattices. Its universal Horn theory is undecidable.
\end{prop}
\begin{proof}
Choose \(X,x_1,\ldots,x_r,T\) as in Lemma~\ref{brick}. We show that \(\rad T\) is finitely generated in this setting. For \(Y\) write
\[
 B(Y)=\{v\in T(Y):g_t(v)=0\text{ for all }g:Y\to X\}.
\]
This is the image in \(T\) of \(J_X^r\). In fact, for \(v=\sum_i(f_i)_t(x_i)\) the composites \(gf_i\) are scalars. Thus \(g_t(v)=0\) for all \(g\) if and only if every \(gf_i\) vanishes, equivalently each \(f_i\) has no left inverse. Hence \(B=\rad T\) by the proof of Lemma~\ref{brick}.

For either category, \(\Hom(Y,X)\) is the kernel of
\[
 R_Y:\bigoplus_{s\in P}\Hom_K(Y_s,X_s)
 \longrightarrow\bigoplus_{s<u}\Hom_K(Y_s,X_u),\qquad
 (g_s)\longmapsto (g_uY_{su}-X_{su}g_s)_{s<u}.
\]
Here \(Y_{su},X_{su}\) denote the structure maps. For a fixed basis of the dual \(X_t^*=\Hom_K(X_t,K)\), the condition on \(v\) says that each \(v\otimes\lambda\), placed in the terminal summand of the dual domain of \(R_Y\), belongs to \(\operatorname{im} R_Y^*\). Indeed the image of the transpose is exactly the annihilator of the kernel. A summand \(y\otimes\mu\in Y_s\otimes X_u^*\) maps to \(Y_{su}y\otimes\mu\) at \(u\) and to \(-y\otimes X_{su}^*\mu\) at \(s\). Expanding in fixed bases of the \(X_u^*\) therefore gives finitely many existential linear systems in the sorts of \(Y\). By Proposition~\ref{pp}, \(B\in\LL\). Every subobject of \(T/B\) has a finitely generated lift and adding \(B\) gives its full inverse image. Consequently \([B,T]\cong\Sub(K^r)\).

The intervals are sublattices in the indicated signature. Conversely any failed universal sentence on \(\LL\) is witnessed by a tuple and finitely many comparisons of terms. For every failed inclusion choose an evaluation object on which it fails. Evaluation preserves meets and joins. Taking a direct sum of the resulting ambient spaces and the corresponding subspaces realizes the entire finite truth pattern in one finite-dimensional subspace lattice. A nonzero ambient space can always be included.

Finally the construction of Proposition~\ref{large} on subspace lattices is expressible by equations with variables for the bottom and top of an interval. Require each variable to lie between these bounds, translating inclusions into meet equations. Directness, total sum, common complements, products and relators are then equations. Nonzero blocks need not be required among the hypotheses. If one
block is zero in the interval, the isomorphisms force all blocks to
be zero and the whole interval collapses. The conclusion that all
generators equal the identity is a finite conjunction of equations,
one for each generator. Each failed implication therefore gives a
nontrivial group image in a general linear group on a subquotient
space. Conversely a permutation representation yields a failure
for some generator in a space of dimension \(3m\) as before. If universal Horn validity were decidable, testing the corresponding finite list of implications would decide whether every such representation was trivial, contradicting \cite{BW}. This last assertion concerns the lattice of formulas, including the zero formula.
\end{proof}

\begin{cor}[The first alternation]
If \(S\) contains a critical poset, both \(\OO_{\mono}(P,K)\) and \(\OO_{\all}(P,K)\) have decidable existential theory and undecidable \(\exists\forall\) theory in the pure order language.
\end{cor}
\begin{proof}
The intervals in Proposition~\ref{intervals} contain coordinate Boolean orders of arbitrary finite rank. One can avoid zero by fixing an extra coordinate in all the subspaces. Every finite poset embeds into such an order by principal downsets, and the dual statement follows by reversing the input poset. Hence an existential sentence can be tested on all orders and assignments of size at most the number of variables. For the other assertion, a failed Horn implication is witnessed by equations and an inequation. Name intermediate term values existentially, testing the required
meets and joins by universal formulas in the order. For example,
\(z=x\wedge y\) requires \(z\le x,z\le y\) and
\(\forall w\,((w\le x\land w\le y)\Rightarrow w\le z)\).
Joins use the dual formula. Removal of the adjoined bottom preserves the fragment. Split the existential choices into cases for which witnesses equal bottom and include both cases for each universal variable. Finite disjunctions of these sentences can again be put in \(\exists\forall\) form over a nonempty order.
\end{proof}

\section{Finite representation type}\label{finite}

Suppose \(S\) avoids \eqref{critical}. In this section we work only with injective structure maps. Kleiner's finite-type theorem over the algebraic closure and the
descent in Lemma~\ref{roots} below give a finite list
\(X_1,\ldots,X_h\) of representatives of all indecomposables.
We first explain how such a list controls the logic. For \(E_i=U(X_i)\) write \(V_{ij}\subseteq\Hom_K(E_i,E_j)\) for the linear space of morphisms from \(X_i\) to \(X_j\) on the ambient spaces.

\begin{lemma}\label{tuples}
Subfunctors of \(U\) correspond, by evaluation, to tuples of subspaces \(A_i\subseteq E_i\) satisfying
\begin{equation}\label{compat}
 V_{ij}A_i\subseteq A_j\qquad(1\le i,j\le h).
\end{equation}
Every such subfunctor is finitely generated. In particular the comparison order is finite for \(K\) finite, and \(\Th(\OO_{\mono}(P,K))\le_T\Th(K)\) in general.
\end{lemma}
\begin{proof}
On finite direct sums the values are forced by the inclusions and projections. Condition \eqref{compat} is sufficient because morphisms between direct sums are matrices of morphisms. Bases at the finitely many \(X_i\)'s generate all values. The assertion for finite \(K\) follows.

To avoid any parameters in the upper reduction, put \(b_*=\sum_i (\dim E_i)^2\). In Lemma~\ref{fg} every nonzero subfunctor now has a generator on a direct sum with terminal dimension at most \(b_*\), by taking \(\dim A_i\) copies of each \(X_i\).
The bound depends only on \(S\) and can be computed from its roots
as explained after Lemma~\ref{roots}. Subspace systems with this
bound are coded by matrices of at most \(b_*\) rows and columns, using spanning columns, together with a marked vector. Inclusions of spans, the existence of a linear comparison and mutual comparison are field formulas with integer coefficients. Translate sentences by quantifying these bounded arrays and using mutual comparison for equality. For each possible terminal dimension \(1,\dots,b_*\) one uses a
separate case. A span inclusion amounts to expressing each spanning
column as a linear combination of the other columns. In comparing
two diagrams one quantifies a matrix on the terminal spaces and
checks that each source column maps into the corresponding target
span and the source mark maps to the target mark. No matrices for
the \(X_i\)'s need be named.
\end{proof}

\subsection{Detecting when the field is recovered}

For \(x=(x_0,(x_s)_{s\in S})\) let
\begin{equation}\label{tits}
 q_S(x)=x_0^2+\sum_s x_s^2+\sum_{s<u}x_sx_u-x_0\sum_s x_s .
\end{equation}
Here \(s<u\) ranges over all strict comparisons in \(S\). A positive root is a nonnegative integer vector with \(q_S(x)=1\).
For this form write \(e_i\) for the unit vector at coordinate
\(i\in\{0\}\sqcup S\). The extra coordinate \(0\) is formal,
distinct from all vertices of \(S\). For a subspace system the coordinates are the ambient dimension \(x_0\) and
\[
 x_s=\dim\bigl(M_s/\textstyle\sum_{u<s}M_u\bigr).
\]

\begin{lemma}\label{roots}
Over every field \(K\), each indecomposable has only scalar
endomorphisms. The coordinate vector gives a bijection between
indecomposable isomorphism classes and positive roots with \(x_0>0\).
Each indecomposable has a model over the prime field of \(K\).
\end{lemma}
\begin{proof}
Over an algebraically closed field these assertions about roots and
endomorphisms are the finite-type root theorem \cite{Dr,DK}.
Specifically, use \cite[Theorem~1.4 and the note following
Theorem~1.6]{DK}. The restriction \(x_0>0\) removes the exceptional
single-column objects of the matrix category. For such a root the
matrix model uses \(x_0\) rows and column blocks of widths \(x_s\).
At \(s\) take the span of all columns in blocks \(u\le s\).
The matrices representing the unique indecomposable form a nonempty
open orbit in the affine matrix space, in the Zariski topology.

Write \(k\) for the prime field of \(K\). We first construct models
over \(k\) of the indecomposables over its algebraic closure
\(\bar k\). If \(k=\Q\), the \(k\)-points are dense in each affine
matrix space over \(\bar k\), so the orbit meets them. If
\(k=\F_p\), the following elementary descent argument replaces
density.

Write \(W=(W_s)_{s\in S}\) for a representative in
\(\bar k^{x_0}\) and \(\sigma\) for the coordinatewise Frobenius map, taking \(p\)-th powers.
The system \(\sigma W\) is indecomposable with the same coordinates,
since \(\sigma\) is a field automorphism. Uniqueness gives an
invertible matrix \(G\) such that \(F=G\sigma\) preserves every
\(W_s\). Choose a finite field \(k_d=\F_{p^d}\) containing all
entries of \(G\) and of bases of the \(W_s\). On \(k_d^{x_0}\)
the semilinear map \(F\) is a permutation. Choose \(a\) divisible
by \(d\) and by its order there. Then \(F^a=1\) on
\(k_a^{x_0}\), where \(k_a=\F_{p^a}\). Indeed \(F^a\) on the
algebraic closure is a matrix times \(\sigma^a\), and the matrix
fixes every standard basis vector.

For the ambient space over \(k_a\), and for each \(W_s\) taken
over \(k_a\), the \(F\)-fixed vectors span the space over \(k_a\).
Otherwise some nonzero linear form \(\lambda\) on that space
would annihilate all its fixed vectors. For any vector \(w\) and
\(c\in k_a\), the sum \(\sum_{j=0}^{a-1}F^j(cw)\) is fixed. Hence
\[
       \sum_{j=0}^{a-1}\lambda(F^j w)c^{p^j}=0
                       \qquad(c\in k_a).
\]
This polynomial has degree at most \(p^{a-1}<p^a\). Its linear
coefficient gives \(\lambda(w)=0\) for every \(w\), a contradiction.
Choose an ambient basis of fixed vectors. Each fixed vector now has
coordinates in \(\F_p\), so the same is true of the spanning vectors
of every subspace. This proves descent to the prime field.

Embed \(\bar k\) in an algebraic closure \(\overline K\) of \(K\).
The models just obtained stay indecomposable over \(\overline K\)
because their endomorphism spaces commute with extension of scalars,
being kernels of finite linear systems, and have dimension one.
Their coordinates are unchanged by base change. By the root theorem
they exhaust the indecomposables there.

For any \(K\)-system \(X\), decompose \(X_{\overline K}\) using
these models. Denote the corresponding sum over \(K\) by \(Y\).
If \(K\) is infinite, the determinant on \(\Hom(X,Y)\) of the
ambient matrix is nonzero at some \(\overline K\)-point and hence
at some \(K\)-point. Equal dimensions of corresponding subspaces
turn that morphism into an isomorphism. If \(K\) is finite, an
isomorphism and its inverse over \(\overline K\) are defined over
some finite extension of degree \(b\). Restriction of scalars yields
\(X^{\oplus b}\cong Y^{\oplus b}\), so \(X\cong Y\) by
Krull--Schmidt. Thus every \(X\) is a sum of the prime-field models
after scalar extension.
\end{proof}

In particular \(b_*=\sum_{q_S(x)=1,\ x_0>0}x_0^2\) over nonnegative
integral \(x\) is independent of \(K\). The elementary recurrence
in the proof of Corollary~\ref{rectangle} computes the full list of
roots for any \(S\) of finite subspace type. Its proof uses only
weak positivity and the finiteness of the list just established.

\begin{prop}\label{fivepoint}
For \(S\) of finite subspace type over any field \(K\) one has
\[
            b(S,K)\ge3\quad\Longleftrightarrow\quad
            S\text{ contains }(1,2,2).
\]
\end{prop}
\begin{proof}
The form \(q_S\) is weakly positive, by the equivalence of parts (b) and (c) of \cite[Theorem~1.4(1)]{DK}, applied over the algebraic closure. In particular \(q_S(y)\ge1\) for every nonzero nonnegative integral vector \(y\). If \(D\) occurs, put \(x_0=3\) and assign one to the five vertices of \(D\), with zero elsewhere. Then \(q_S(x)=9+5+2-15=1\), so Lemma~\ref{roots} applies. The witness can also be taken directly from the three-dimensional system in Lemma~\ref{seed} and extended by sums.

Conversely, any positive root with \(x_0>3\) can be reduced to one with \(x_0=3\). Write \(B(x,y)=q_S(x+y)-q_S(x)-q_S(y)\). The identity \(2=\sum_i x_i B(x,e_i)\) gives an index in the support with \(B(x,e_i)>0\). As long as \(x_0>3\), weak positivity gives \(1\le q_S(x-e_i)=2-B(x,e_i)\), so this predecessor is again a root. The sum of its entries drops by one.

Since four incomparable points are excluded, Dilworth's theorem \cite{Dil} partitions \(S\) into three chains \(C_i\), allowing empty chains. For a root with \(x_0=3\) put \(n_i=\sum_{s\in C_i}x_s\) and let \(c\) be the sum of \(x_sx_u\) over comparable pairs in different chains, counted once. Expanding \(q_S\) gives
\[
 1=c+\sum_{i=1}^3
 \left(\frac{(n_i-2)(n_i-3)}{2}
       +\sum_{s\in C_i}\frac{x_s(x_s-1)}{2}\right).
\]
All terms are nonnegative integers. A zero parenthesis means two or three support vertices of weight one. A parenthesis equal to one still requires nonempty support. If \(c=0\), two chains supply a pair each and the third a singleton, without cross comparisons. If \(c=1\), every chain supplies at least two vertices of weight one, with just one cross comparison among the supports. Delete one endpoint of that comparison and select a singleton on its chain and two elements on each other chain. This again gives \(D\).
\end{proof}

\begin{prop}\label{field}
If \(S\) has finite subspace type and \(b(S,K)\ge3\), then \(\Th(K)\le_T\Th(\OO_{\mono}(P,K))\).
\end{prop}
\begin{proof}
In the quotient of Lemma~\ref{head}, require height exactly three, meaning three strict steps are possible but four are impossible. Choose three atoms with join the top, such that the join of any two contains an atom distinct from both. In the semisimple head these are three independent simple summands. A third atom in each pairwise join projects nontrivially onto both summands, so they are isomorphic. By Lemma~\ref{roots} the endomorphism ring of every simple functor is \(K\). Thus every accepted lattice is \(\Sub(K^3)\), and one exists by Lemma~\ref{brick}.

Its atoms and coatoms are the points and lines of a projective plane. Choose a line at infinity, two affine axes meeting at the origin and a nonzero unit point on each. These choices define affine coordinates, and parallelism means sharing a point at infinity. The line through the units gives direction of slope \(-1\). Parallels in this direction transfer a coordinate between axes. Constructing \((a,b)\) by axis parallels and projecting in that direction onto the horizontal axis gives \(a+b\). The parallel through \((a,0)\) to the line through \((1,0),(0,b)\) meets the vertical axis at \((0,ab)\). These constructions use incidences alone, with a line parallel to
itself allowed. The direction through the two units is distinct
from each axis direction, and the line through \((1,0),(0,b)\)
is never vertical, even for \(b=0\). Thus the indicated intersections
are unique, including over \(\F_2\). All admissible coordinate choices give \(K\), so existentially quantify the choices, including \(T\), when translating any field sentence.
\end{proof}

\subsection{When the only geometry is a projective line}

\begin{prop}\label{small}
If \(S\) avoids \eqref{critical} and \(D\), the order \(\OO_{\mono}(P,K)\) has a description uniform in \(K\) by finitely many cases over a pure set with three distinguished elements. It satisfies Theorem~\ref{main}(3).
\end{prop}
\begin{proof}
Use one fixed partition of \(S\) into three chains \(C_1,C_2,C_3\),
allowing some of them to be empty. Over every field each indecomposable has ambient dimension at most two by Proposition~\ref{fivepoint}. In dimension two an indecomposable has at least three distinct lines among the assigned subspaces, since a system with at most two lines splits in a suitable basis. Each chain contains at most one line value, so there are exactly three, one on each chain. Conversely any such triple forces all endomorphisms to be scalar. A change of basis sends these three ordered lines to
\[
        L_1=K e_1,\qquad L_2=K e_2,\qquad L_3=K(e_1+e_2).
\]
Thus the complete list over the closure is defined over the prime field. It consists of the nondecreasing assignments of zero or full space in dimension one, and the nondecreasing assignments of zero, \(L_i\) or full plane on \(C_i\) in dimension two with all three lines present. Only assignments respecting cross comparisons are retained. Distinct normalized assignments in this list are nonisomorphic because an isomorphism respects the dimensions at every index.

The normalization and scalar calculation work over every field,
including \(\F_2\). Lemma~\ref{roots} excludes further types.

A subfunctor value in Lemma~\ref{tuples} is now zero, full or a line in the common projective line \(L=\mathbb P^1(K)\). We verify that \eqref{compat} uses just equality of line labels and the constants \(L_i\) in \(L\).
\begin{enumerate}
\item If either ambient space is one-dimensional, maps are described by a common image or kernel bound using zero, full space and the distinguished lines. Intersections or sums of these bounds introduce no other lines.
\item Between planes, if \(V_{ij}\) contains an invertible map, every nonvacuous constraint sends a source line into a target line. These lines are equal because the index imposing the constraint belongs to the same chain in both systems. Thus the maps preserve a subset of the three lines. With zero, one or two constraints, a basis on two distinguished lines including those constrained gives all, triangular or diagonal matrices, respectively. Each such space is spanned by rank-one maps with distinguished kernel and image. With three constraints the maps are scalars and the only test is \(A_i\subseteq A_j\).
\item If there is no invertible map, every nonzero member has rank one. For a rank-one map \(v\lambda\), with \(v\) a target vector and
\(\lambda\) a linear form on the source, each morphism condition says that \(\lambda\) vanishes on a specified source space or \(v\) belongs to a specified target space. Split these finitely many alternatives in all ways. For each choice the allowed vectors and functionals form subspaces with bases given by distinguished directions and by functionals with distinguished kernels. Their products span all the maps for that choice and are allowed. In these cases a rank-one test says that \(A_i\) is contained in the kernel or \(A_j\) contains the image.
\end{enumerate}
The case distinction itself is independent of \(K\). An invertible map exists between planes precisely when the source dimensions at all grades are bounded by the corresponding target dimensions, since then the identity works in the normalized coordinates. The rank-one tests and tuple inclusions are also independent of \(K\).

Consequently over an infinite field all sentences reduce to the theory of an infinite pure set with three named distinct points. Equality patterns decide this theory, by allowing a quantified variable to reuse a previous label, equal a distinguished label, or take a fresh one. This proves decidability and elementary equivalence for all infinite fields.

For finite \(K\), split the value on each plane into zero, full, one of the three distinguished lines, or an unspecified other line. Split the one-dimensional values into zero or full. Omit the all-zero tuple. For each fixed choice the constraints are either impossible or a list of equalities among the unspecified lines. There are no requirements of distinctness between two such lines. If the equivalence relation generated by these equalities has \(j\) classes, the contribution is \((q-2)^j\), including the constant contribution for \(j=0\). These cases are disjoint and exhaustive. Summation proves the polynomial assertion.
\end{proof}

This proves Theorem~\ref{main}. The partition into chains is used simultaneously at every indecomposable. Its role is to align the three marked directions in all the planes.

\section{Rectangles and stars}\label{grid}

Write \([m]=\{1,\ldots,m\}\) with the usual order.

\begin{cor}\label{rectangle}
For \(P=[m]\times[n]\), \(m\le n\), the order with injective structure maps has the following classification.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Grid & Conclusion for \(\OO_{\mono}(P,K)\)\\
\midrule
\(m\le 2\) & Finite over every field\\
\(m=3,\ n=3,4\) & Decidable over every field\\
\(m=3,\ n=5\) & Theory of the same Turing degree as \(K\)\\
\(m=3,\ n\ge6\), or \(m\ge4\) & Undecidable over every field\\
\bottomrule
\end{tabular}
\end{center}
In the middle two rows the order is finite over finite fields. The last row holds also for \(\OO_{\all}(P,K)\).
\end{cor}

\begin{proof}
For \(m\le2\) the assigned subspaces belong to at most two flags. They are simultaneously coordinate. Indeed, append zero and the full space to the flags \(F_i,G_j\), then in each \(F_i\cap G_j\) take a complement to the sum of the two preceding intersections \(F_{i-1}\cap G_j\) and \(F_i\cap G_{j-1}\). The complements give a direct sum by induction, using that the overlap of those preceding spaces is \(F_{i-1}\cap G_{j-1}\). Thus all indecomposables have ambient dimension one. There are only finitely many supports and Lemma~\ref{tuples} gives finiteness.

For \(m\ge4\) use four incomparable points on an antidiagonal. For \(m=3,\ n\ge6\), choose the two columns \(5,6\) in row one, \(3,4\) in row two, \(1,2\) in row three. This gives \((2,2,2)\). For \(3\times n\) with \(n\le5\), there is no four-element antichain. In a disjoint union of three chains each chain must occupy its own row, since points on one row are comparable. The sets of columns of the chains are disjoint for the same reason, so none of the three-chain critical posets fits. An induced \(\mathsf N\) needs at least two columns, disjoint from the four-chain's columns. It also needs at least two rows, forcing the disjoint four-chain into one row and hence into four distinct columns.

For the remaining threshold, a copy of \(D\) in a three-row grid needs five distinct columns. Indeed its three chains have disjoint row sets, forcing each into one row, and the column sets are disjoint. In \(3\times5\) take
\[
 (1,4)<(1,5),\qquad (2,2)<(2,3),\qquad (3,1).
\]
These points avoid the maximum and have the required induced order. This proves the classifications by Theorem~\ref{main}.

The following root counts give an independent finite check of the dimension threshold. By \cite{Dr,DK} the form \eqref{tits} is weakly positive on nonzero nonnegative integer vectors in these cases. Put \(B(x,y)=q_S(x+y)-q_S(x)-q_S(y)\). Generate the sets of positive roots by height \(\sum x_i\) via
\[
 R_1=\{e_i:i\in\{0\}\cup S\},\qquad
 R_{h+1}=\{x+e_i:x\in R_h,\ B(x,e_i)=-1\}.
\]
For any root of height greater than one, \(2=\sum x_i B(x,e_i)\) gives an index in its support with \(B(x,e_i)>0\). Weak positivity yields \(1\le q_S(x-e_i)=2-B(x,e_i)\), so this is a valid predecessor. The recurrence terminates by Lemma~\ref{roots} and finiteness of the representation type. The roots with \(x_0=0\) are the unit vectors supported in \(S\).

\begin{center}
\small
\begin{tabular}{@{}l l rrr@{}}
\toprule
Grid & Nonzero layer sizes \(|R_1|,|R_2|,\ldots\) & \(x_0=1\)&\(x_0=2\)&\(x_0=3\)\\
\midrule
\(3\times3\)& \(9,8,9,1,1\) &19&1&0\\
\(3\times4\)& \(12,11,18,4,4,3\) &34&7&0\\
\(3\times5\)& \(15,14,30,10,10,15,3,3,5\) &55&28&8\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, the following complete loop uses set insertion. Here \(S\) is the grid without its maximum, and \(\sim\) means distinct and comparable.
\begin{verbatim}
I = {0} union S
R = {unit(i) for i in I}
while R is nonempty:
    record size(R) and histogram of x[0] over R
    next = empty set
    for x in R:
        if 2*x[0] - sum(x[s] for s in S) == -1:
            insert x + unit(0) into next
        for i in S:
            c = sum(x[j] for j in S if j ~ i)
            if 2*x[i] - x[0] + c == -1:
                insert x + unit(i) into next
    R = next
\end{verbatim}
The counts for \(x_0=3\) agree with Proposition~\ref{fivepoint}.
\end{proof}

\begin{prop}\label{star}
Let \(P\) consist of \(a\) incomparable elements below \(t\). The two orders coincide up to isomorphism. Their theory is decidable exactly for \(a\le3\). For \(a=3\) over \(\F_q\) there are \(q+27\) classes.
\end{prop}
\begin{proof}
A diagram on this poset splits into its image system and summands supported away from the terminal vertex, by choosing complements to the individual kernels. Projection and inclusion preserve the mark. This proves the assertion about orders. Four or more branches give \eqref{critical}, while at most two give simultaneous coordinate systems.

For three branches the indecomposables are the eight systems \(D_J\), \(J\subseteq\{1,2,3\}\), with one-dimensional center and full branches exactly on \(J\), together with a plane \(B\) carrying three distinct lines \(\ell_i\). Here is a direct verification. Split off any common line of all three subspaces by projecting onto it. For a line contained in two subspaces but outside the third, choose a projection killing the third. A line exterior to the sum can be split off by killing the sum. For a line of one subspace outside the sum of the other two, kill that sum. These projections respect all three subspaces, so the process continues on their kernels. When none applies, each pair is complementary and the third space is the graph of an isomorphism. A basis splits it into copies of \(B\). The displayed types are indecomposable by their scalar endomorphisms. Proposition~\ref{small} proves decidability.

For a subfunctor let \(\mathcal J\) consist of those \(J\) where its value at \(D_J\) is full, and let \(H\) be its value at \(B\). The maps among the \(D_J\)'s require \(\mathcal J\) to be upward closed. Maps between \(D_J\) and \(B\) impose exactly
\[
 J\in\mathcal J\ \Longrightarrow\ \bigcap_{i\in J}\ell_i\subseteq H,\qquad
 J\notin\mathcal J\ \Longrightarrow\ H\subseteq\sum_{i\notin J}\ell_i .
\]
Indeed, the images of the generator fill the intersection, and maps in the other direction are the forms vanishing on the indicated sum. For \(H=0\) only pairs and the triple are allowed, giving nine choices. For \(H=K^2\) all pairs and the triple are required, giving nine choices. For \(H=\ell_i\) the two pairs containing \(i\) and the triple are required, with \(\{i\}\) and the complementary pair optional. For each other line precisely the pairs and the triple occur. The zero subfunctor is excluded. Thus the answer is
\[
 9+9+3\cdot4+(q-2)-1=q+27.\qedhere
\]
\end{proof}

\begin{remark}[Three subspaces and Dedekind's lattice]\label{dedekind}
The count distinguishes lattice terms from arbitrary pp formulas. Write \(X_i\) for the three subspace predicates. The terms in \(X_1,X_2,X_3\) using sums, intersections and the two constants give precisely the thirty tuples whose value \(H\) at \(B\) is zero, full or one of the three distinguished lines. Indeed those five subspaces are closed under both operations. Conversely, for an admissible tuple define
\[
 d=\sum_{J\in\mathcal J}\ \bigcap_{i\in J} X_i,\qquad
 e=\bigcap_{J\notin\mathcal J}\ \sum_{i\notin J} X_i .
\]
Empty sums and intersections give the two constants. Both terms have the required values at all \(D_J\), by upward closure, and the compatibility conditions give \(d(B)\subseteq H\subseteq e(B)\). For \(H=0\) use \(d\), for \(H=K^2\) use \(e\), and for \(H=\ell_i\) use \(d+(X_i\cap e)\). With the two constants omitted this gives the classical count of twenty-eight \cite{Ded}. Indeed every term containing a constant simplifies to a constant or a term without constants, and neither constant is obtained from the three generators alone, by evaluating at the triple of full spaces or the triple of zero spaces. Over \(\F_q\) the \(q-2\) additional pp classes correspond exactly to the other lines of \(B\). The comparison order excludes the zero formula.
\end{remark}

\section{Realization in persistence}\label{topology}

Use finite diagrams of subcomplex inclusions in a finite CW complex,
indexed by \(P\). Thus subcomplexes are nested along comparisons,
and the empty subcomplex is permitted. We impose no intersection
condition on incomparable grades. We compare the resulting homology diagrams by \emph{all} linear natural transformations preserving a nonzero terminal class. No lifting of the transformations to continuous maps is required.

The additive image of a family of diagrams consists of direct summands of finite direct sums of its members. The distinction between realizability and membership in that image is important over extensions of the prime field. For the algebraic background, including descent of additive realizability and the role of algebraic structure constants, see \cite[Section~10]{BBOS}.

\begin{lemma}\label{retract}
Passing from a full additive subcategory of diagrams to its closure under direct summands leaves the order of marked classes unchanged, up to isomorphism.
\end{lemma}
\begin{proof}
If \(pi=1_X\) with \(i:X\to M\), \(p:M\to X\), then \((X,x)\) is mutually comparable with \((M,i_t x)\), since \(p_t i_t x=x\ne0\). Thus every new class has an old representative. Fullness preserves and reflects comparisons between the old representatives.
\end{proof}

\begin{theorem}\label{positive}
For every field \(K\) and every fixed \(j\ge1\), the classification of Theorem~\ref{main} for diagrams with injective structure maps holds for the order of marked \(H_j(-;K)\) diagrams with injective homology maps. In finite subspace type every injective diagram is realized in this
way and the geometric order is isomorphic to \(\OO_{\mono}(P,K)\). When \(S\) contains a critical poset, the undecidability conclusion holds also without requiring injective homology maps.
\end{theorem}
\begin{proof}
Let \(k\) be the prime field of \(K\). First recall the cellular argument over \(k\), related to \cite[Theorem~2]{CZ} and
\cite[Proposition~5.8]{Les}. We give the details for finite posets. Given a diagram \(M\), choose a basis at each vertex. At grade \(s\) introduce a \(j\)-sphere for each basis vector of \(M_s\), with a common basepoint present at every grade. At grade \(u\) the spheres born at \(s\le u\) freely generate a space mapping onto \(M_u\) by the structure maps. Attach \((j+1)\)-cells at \(u\) for a basis of the kernel. Over \(\F_p\) lift coefficients to integers, and over \(\Q\) clear denominators. For \(j=1\) use words in the loops with the prescribed exponent sums. For \(j>1\) use the pinch map followed by maps of the prescribed
degrees. In both cases the cellular boundary of each new cell
is the desired integral column. The boundary out of the group
generated by the spheres is zero. Cells are present at all grades above their birth. Earlier relations lie in the required kernel by functoriality. Thus cellular homology in degree \(j\), with its induced maps, gives exactly \(M\). Extension of scalars gives \(M\otimes_k K\) over \(K\), preserving injectivity whenever imposed. Conversely any diagram of cellular homology over \(K\) is extended from \(k\) by the chain complex base change formula. Injectivity can be checked after this field extension.

Suppose first that \(S\) is of finite subspace type. By
Lemma~\ref{roots}, every injective diagram is a direct sum of diagrams
extended from \(k\). Their sum over \(k\) is again injective, so the
construction above realizes the given diagram over \(K\) up to
isomorphism. The mark is an arbitrary vector in homology with
coefficients in \(K\), which need not descend to \(k\). Transport
it along this isomorphism. Fullness of the allowed comparisons
gives the asserted isomorphism of orders.

In the critical case, take the full subcategory of realized diagrams, with or without the injectivity condition, and close it under summands. Finite sums are realized by disjoint unions. The closure is Hom-finite and idempotent complete, so Lemmas~\ref{fg}, \ref{head}, \ref{brick} and Proposition~\ref{large} apply there. Indeed their proofs need only finite sums, split idempotents, finite-dimensional morphism spaces and the indicated evaluation functor. The systems in Proposition~\ref{five} are defined over \(k\), with all their assigned sums commuting with base change. The cellular construction realizes them. They keep their scalar endomorphism rings in this full subcategory. Lemma~\ref{retract} now transfers undecidability to the geometric order.
\end{proof}

\begin{prop}\label{zero}
Let \(\mathcal U(P)\) be the inclusion order of nonempty upper sets of \(P\). The comparison order for ordinary \(H_0\) with injective maps is the order of nonempty antichains of \(\mathcal U(P)\), ordered by reverse inclusion of the upper sets they generate in \(\mathcal U(P)\). In particular this order is finite and independent of \(K\).
\end{prop}
\begin{proof}
Injectivity identifies the components at each grade with a subset of the terminal components. Each terminal component contributes a one-dimensional indicator diagram \(D_A\) on some nonempty upper set \(A\). Conversely any finite sum of these indicators is realized by isolated vertices with their assigned upper sets as supports. One may add a constant vertex with zero coefficient in the mark if nonempty spaces are desired.

For a marked sum record the supports of the terminal components with nonzero coefficient. A morphism \(D_A\to D_B\) may have arbitrary terminal scalar if
\(A\subseteq B\). Otherwise its terminal scalar must vanish by
naturality. Thus a marked sum with support family \(\mathcal A\) compares to one with family \(\mathcal B\) exactly when each \(B\in\mathcal B\) contains some \(A\in\mathcal A\). Necessity follows by inspecting the matrix row at each nonzero target coordinate. Conversely choose one such source for each row and rescale its coefficient to the required target value. Mutual comparison therefore means equality of the generated upper sets. Their unique minimal antichains give the result.
\end{proof}

\section{When terminal images determine the marked order}
\label{sec:terminal-forest}

Let \(S=P\setminus\{t\}\). For every diagram \(M\) put
\[
 (RM)_s=\operatorname{im}(M_{st}:M_s\longrightarrow M_t)
 \quad(s\in P),
\]
with inclusions as structure maps. The canonical epimorphism
\(\pi_M:M\to RM\) is the identity at \(t\). This is the case of a
single maximum of Simson's adjustment functor \cite{Sim},
as described in \cite[equation~(2.3)]{SS}. Write \(R\) also for its action on marked classes,
leaving the mark unchanged. This is well-defined because naturality
implies that \(f_t\) carries \((RM)_s\) into \((RN)_s\) for every
map \(f:M\to N\). Let \(J\) denote the canonical order
embedding of \(\OO_{\mono}(P,K)\) in \(\OO_{\all}(P,K)\).

\begin{lemma}\label{lem:terminal-fibres}
For every finite \(P\) with greatest element \(t\), the map \(R\)
has a left adjoint \(L\) and a right adjoint \(J\) on marked orders.
Both are order embeddings, and
\[
                 R^{-1}(z)=[Lz,Jz].
\]
\end{lemma}
\begin{proof}
Identify an injective diagram \(X\) with its system of subspaces
of \(X_t\). A map \(M\to X\) kills the kernel of each \(M_{st}\) by naturality
and injectivity in \(X\). It factors uniquely through \(\pi_M\),
proving \(R\dashv J\). In the other direction form the diagram
\[
  (F_X)_s=\bigoplus_{r\le s}X_r\quad(s<t),
  \qquad (F_X)_t=X_t .
\]
Below \(t\) use the inclusions of summands, and into \(t\) use
the sum of the given inclusions into \(X_t\). Then \(RF_X=X\).
A terminal linear map \(h:X_t\to M_t\) extends to \(F_X\to M\)
exactly when \(h(X_r)\subseteq (RM)_r\) for every \(r<t\).
Indeed, lift each restriction \(h|_{X_r}\) independently to
\(M_r\) and propagate it along the structure maps of \(M\).
The condition is precisely that \(h\) induce \(X\to RM\).
With the prescribed marks this gives
\[
      [F_X,x]\le [M,y]\quad\Longleftrightarrow\quad
                 [X,x]\le R[M,y].
\]
Thus \([F_X,x]\) depends only on \(z=[X,x]\) and defines \(Lz\).
The two adjunctions and \(RL=RJ=1\) show that \(L\) and \(J\)
reflect order. For any class \(w\) we have \(Lz\le w\le Jz\)
exactly when \(z\le Rw\le z\), proving the fibre assertion.
\end{proof}

\begin{theorem}\label{thm:terminal-forest}
Over each field \(K\) the following conditions are equivalent.
\begin{enumerate}
\item For every \(c<t\), the principal ideal
      \(\{s\in P:s\le c\}\) is a chain.
\item For every diagram \(M\), the map \(\pi_M\) has a section
      in the category of diagrams.
\item The embedding \(J\) is onto.
\end{enumerate}
Under these conditions all three cases of Theorem~\ref{main}
apply to \(\OO_{\all}(P,K)\), including the count over finite
fields in the third case.
\end{theorem}
\begin{proof}
The first condition says that the Hasse diagram of \(S\) is a
forest directed away from its minimal vertices. It allows branches
to meet at \(t\). Choose sections \(\sigma_c:(RM)_c\to M_c\)
in a linear extension of \(S\). At a minimal vertex any linear
section works. Otherwise \(c\) has a unique immediate predecessor
\(p\), and every vertex strictly below \(c\) is at most \(p\).
On \((RM)_p\subseteq(RM)_c\) prescribe
\(\sigma_c=M_{pc}\sigma_p\). This lifts the inclusion by
functoriality. Extend to a section on a complement by lifting
a basis. The equations along covers give all equations below
\(t\), and \(\sigma_t=1\) gives the rest. Equivalently, the
restriction of \(RM\) to \(S\) is a projective quiver
representation, a special case of the criterion in \cite{EE}.
Here the quiver has one arrow per cover in \(S\), directed upwards.
Each comparable pair is joined by a unique directed path, and each vertex has at most one incoming arrow. Each corresponding map is injective. The sections need only be chosen for each \(M\).
Since both comparisons fix the mark, \(JR=1\) on the order.
This extends the splitting used in Proposition~\ref{star}.

Conversely, take incomparable \(a,b\le c<t\). For \(r\in P\)
write \(P_r\) for the diagram freely generated by one vector at
\(r\), with value \(K\) on its principal upper set. Form \(M\)
from \(P_a\oplus P_b\) by identifying the two generators only
at \(t\). Mark \(1\) in the resulting copy of \(K\).
The image diagram \(X=RM\) is the indicator of
\(\mathord{\uparrow}a\cup\mathord{\uparrow}b\).
For a map \(X\to M\), naturality from \(a,b\) to \(c\)
forces the image of \(1\) at \(c\) to belong to both coordinate
axes of \(M_c=K^2\), so its image at \(t\) is zero. Thus
\[
                 [M,1]<J[X,1],\qquad R[M,1]=[X,1].
\]
As \(RJ=1\), the first class has no injective representative.
The construction works with all other vertices of \(P\) present.
\end{proof}

\begin{cor}\label{cor:terminal-height}
If \(S\) has finite subspace type, the two marked orders have
the same first-order theory exactly under the chain condition
of Theorem~\ref{thm:terminal-forest}.
\end{cor}
\begin{proof}
By Lemma~\ref{fg} the opposite injective order is the lattice of
subfunctors of terminal evaluation \(U\) with zero removed.
Indeed every subfunctor is generated by bases of its values
on a finite list of indecomposables. The sum of the dimensions
of those values increases strictly under proper inclusion, so
\(U\) has finite length. Every subfunctor lies on a composition
series, obtained by splicing series of the subfunctor and its
quotient. By Jordan--H\"older every element of the injective
order therefore belongs to a chain of maximum cardinality.

If the condition fails, take such a chain through
\(z=[X,1]\) in the preceding proof. Lift its elements below
\(z\) using \(L\), and those above \(z\) using \(J\).
Replace \(z\) by \(Lz<Jz\), which are distinct by
Lemma~\ref{lem:terminal-fibres} and the example. Applying \(R\)
shows that comparisons between different fibres are strict.
Existence of a chain of this increased finite cardinality is a
first-order sentence distinguishing the orders.
\end{proof}

\paragraph{Homology diagrams.}
For the geometric orders of Section~\ref{topology} the same
canonical criterion holds in every degree \(j\ge0\).
For \(j\ge1\) both constructions \(R,F\) commute with extension
of scalars from the prime field, since images and finite sums
do. Thus they preserve realizability by the cellular construction
of Theorem~\ref{positive}. The obstruction above is defined over
the prime field as well. In finite subspace type the height
argument applies by Theorem~\ref{positive}.

For ordinary \(H_0\), the image system at each grade is spanned
by the terminal components met at that grade. It is a sum of
upper-set indicators and is realizable by Proposition~\ref{zero}.
For an indicator on a nonempty upper set \(A\), realize \(F_X\)
by one vertex born at each \(r\in A\setminus\{t\}\), joining them
by a tree only at \(t\). If \(A=\{t\}\), use a single terminal
vertex. Take disjoint unions for sums. The obstruction uses just
two vertices born at \(a,b\) and an edge born at \(t\).
Here the height argument works for every \(P\), since the
injective order is the reverse inclusion order of nonempty
upper sets in the finite poset \(\mathcal U(P)\), and each
such set lies on a longest chain by adding or removing one
element at a time. In particular the description in
Proposition~\ref{zero} holds without the injectivity assumption
exactly under the same chain condition.

\paragraph{Further questions.}
A classification for unrestricted maps on posets failing the
chain condition remains open here outside the cases covered by
the obstructions. Other questions concern morphisms induced by
maps of filtered spaces and marks required to extend coherently
over all grades.

\subsection*{Provenance}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, literature searches, counterexample tests, programming and revision. The manuscript was drafted primarily with these tools. The author followed parts of the proofs. The supplement checks the five critical configurations. The mathematical proofs do not depend on these experiments.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\small
\bibitem{Lip}
L. Lipshitz, The undecidability of the word problems for projective geometries and modular lattices,
\emph{Trans. Amer. Math. Soc.} \textbf{193} (1974), 171--180.
\bibitem{BBOS}
U. Bauer, M.~B. Botnan, S. Oppermann and J. Steen,
On the additive image of zeroth persistent homology,
\emph{Trans. London Math. Soc.} \textbf{13} (2026), e70027.
\doi{10.1112/tlm3.70027}. See also \arxiv{2501.09132}.

\bibitem{BW}
M.~R. Bridson and H. Wilton,
The triviality problem for profinite completions,
\emph{Invent. Math.} \textbf{202} (2015), 839--874.
\doi{10.1007/s00222-015-0578-8}.

\bibitem{CZ}
G. Carlsson and A. Zomorodian,
The theory of multidimensional persistence,
\emph{Discrete Comput. Geom.} \textbf{42} (2009), 71--93.
\doi{10.1007/s00454-009-9176-0}.

\bibitem{Ded}
R. Dedekind, Ueber die von drei Moduln erzeugte Dualgruppe,
\emph{Math. Ann.} \textbf{53} (1900), 371--403.

\bibitem{Dil}
R.~P. Dilworth,
\href{https://mathweb.ucsd.edu/~asuk/dilworth.pdf}{A decomposition theorem for partially ordered sets},
\emph{Ann. of Math.} \textbf{51} (1950), 161--166.

\bibitem{Dr}
Yu.~A. Drozd,
Coxeter transformations and representations of partially ordered sets,
\emph{Funct. Anal. Appl.} \textbf{8} (1974), 219--225.
\doi{10.1007/BF01075695}.

\bibitem{DK}
Yu.~A. Drozd and E.~A. Kubichka,
\href{https://admjournal.luguniv.edu.ua/index.php/adm/article/view/997}{Dimensions of finite type for representations of partially ordered sets},
\emph{Algebra Discrete Math.} \textbf{3} (2004), no.~3, 21--37.
\arxiv{math/0404242}.

\bibitem{Dud}
S.~M. Dudakov,
On theories of the subsets algebra and the subspaces lattice for finite linear spaces,
\emph{Vestnik TVGU. Ser. Prikl. Matem.} (2025), no.~1, 5--13.
\doi{10.26456/vtpmk728}.

\bibitem{EE}
E. Enochs and S. Estrada, Projective representations of quivers,
\emph{Comm. Algebra} \textbf{33} (2005), 3467--3478.
\doi{10.1081/AGB-200058181}.

\bibitem{FK}
P. Franek and M. Kr\v{c}\'al,
Persistence of zero sets,
\emph{Homology Homotopy Appl.} \textbf{19} (2017), no.~2, 313--342.
\doi{10.4310/HHA.2017.v19.n2.a16}.

\bibitem{HTZ}
C. Herrmann, Y. Tsukamoto and M. Ziegler,
On the consistency problem for modular lattices and related structures,
\arxiv{1607.03315} (2016).

\bibitem{Jen}
J. Jendrysiak, Computing homomorphisms of poset representations
with applications to multiparameter persistence, \arxiv{2604.10381} (2026).

\bibitem{Kl}
M.~M. Kleiner,
Partially ordered sets of finite type,
\emph{J. Soviet Math.} \textbf{3} (1975), 607--615.
\doi{10.1007/BF01084663}.

\bibitem{Les}
M. Lesnick, The theory of the interleaving distance on
multidimensional persistence modules,
\emph{Found. Comput. Math.} \textbf{15} (2015), 613--650.
\arxiv{1106.5305}.

\bibitem{Pr}
M. Prest, \emph{Model Theory and Modules},
London Mathematical Society Lecture Note Series 130,
Cambridge University Press, 1988, Chapter~12.

\bibitem{SS}
R. Schiffler and R.-J. Serna, A geometric realization of
socle-projective categories for posets of type \(\mathbb A\),
\arxiv{1912.00427} (2019).

\bibitem{Sim}
D. Simson, Posets of finite prinjective type and a class of orders,
\emph{J. Pure Appl. Algebra} \textbf{90} (1993), 77--103.
\doi{10.1016/0022-4049(93)90138-J}.
\end{thebibliography}
\end{document}